\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{needspace}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{A Polynomial-Time Algorithm for Exact Equilibria\\
in Bayesian Simple Security Games}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{November 24, 2026}

\begin{document}
\maketitle

\begin{abstract}

We give a deterministic polynomial-time algorithm for computing an exact
Bayes--Nash equilibrium of an explicitly tabulated simultaneous Bayesian
simple security game.

\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex and combined the ideas and improved the running time iteratively. During this process, the author obtained several interesting algorithms with incrementally better running times: $L^{O(\sqrt{d})}$ where $d = \min(k,m)$, $poly(N, 1/\epsilon)$, $(2+d)^{O(d)}poly(L)$, $(2+L)^{O(log(2+n))}$, $O(L^{71})$ and finally a deterministic $O(L^4)$ algorithm, randomized $O(L^{10/3})$ algorithm and a longer proof of a $O(L^{7/2})$ time algorithm. This paper presents a simplified $L^{O(1)}$ time algorithm.

\section{The game and exact recovery}\label{sec:recovery}

In a simultaneous Bayesian simple security game, the defender chooses
exactly $r$ of $m$ targets to cover, where $m\ge1$ and
$r\in\{0,\ldots,m\}$. The attacker observes its type
$i\in\{1,\ldots,k\}$ and chooses one target. The type is drawn from a
common prior $\pi$, with $\pi_i\ge0$ and $\sum_i\pi_i=1$. The defender
knows the prior and does not observe the realized type. The players
choose their actions simultaneously. If type $i$ attacks target $j$,
its payoff is $a_{ij}$ when $j$ is uncovered and $a_{ij}-b_{ij}$ when
it is covered, with $b_{ij}\ge0$. The defender's payoffs in the two
cases are $c_j$ and $c_j+d_j$, with $d_j\ge0$. If the defender covers
target $j$ with probability $x_j$, the cost to type $i$ of attacking it,
defined as the negative of its expected payoff, is
\[
 F_{ij}(x_j)=-a_{ij}+b_{ij}x_j .
\]

The input gives $m$, $k$, $r$, the covered and uncovered payoff tables,
and the prior. Each rational is encoded as a numerator and a positive
denominator, both in binary. Let $L$ be the total bit length of the
input. Rational subtraction gives the payoff differences in polynomial
bit time.
The defender has $\binom{m}{r}$ pure defenses. For even $m$ and
$r=m/2$, choosing one target from each of $m/2$ disjoint pairs
already gives $2^{m/2}$ defenses. Conitzer asks whether an
equilibrium can be computed in time polynomial in the size of the
input~\cite{conitzer}.

\begin{theorem}\label{thm:main}
An exact Bayes--Nash equilibrium of this game can be computed
deterministically in $L^{O(1)}$ bit operations. The output consists
of a rational distribution on targets for every attacker type and
a rational lottery on at most $m$ pure defenses.
\end{theorem}

\paragraph{Proof overview.}
Specifying which attacks may carry positive probability and assigning
a status to each target gives a linear system for the equilibrium
conditions. A determinant bound shows that feasibility with a small
enough residual implies exact feasibility of that system.

Section~\ref{sec:sweep} constructs candidate coverages by sweeping
the quotas in an auxiliary allocation market. In
Section~\ref{sec:search}, each trial uses a small set of coverage
quotes and tests the linear system specified by the resulting
coverage. On failure, omitted bids that would block the trial
allocation guide the next selection of quotes. A stable allocation
of the full market serves as a reference for bounding the number
of trials.

\paragraph{Boundary cases and zero priors.}
For $r=0$ or $r=m$, the defense is unique. Pair it with a best
response for each type. Otherwise, let $S=\{j:d_j>0\}$ and
$m_+=|S|$. If $m_+\le r$, cover every target in $S$ and fill the
remaining slots in target order. This defense attains the maximum
possible defender payoff at each attacked target, so it is a best
response to every attack strategy. Pair it with a best response
for each type. In both cases, find the least-index minimizing target
for each type by scanning the cost table in polynomial bit time.

In the remaining case, $0<r<m_+$. The market proposes coverages
with $x_j=0$ for $j\notin S$. The equilibrium test accounts for
defender deviations to any $r$-element subset and attacker
deviations to any of the $m$ targets. Types with zero prior contribute
zero to both players' expected payoffs. Omit them during the
computation and assign each a best response at the final coverage.
Relabel the retained types consecutively and use $k$ for their number.
Their priors are positive and sum to one.

\paragraph{Implementing a coverage vector.}
Every mixed defense has marginals $x_j\in[0,1]$ with $\sum_j x_j=r$.
Conversely, given any such $x$, set $s_0=0$ and
$s_j=\sum_{\ell=1}^{j}x_\ell$. The half-open intervals
$[s_{j-1},s_j)$ partition $[0,r)$, with empty intervals for
$x_j=0$. Draw $u$ uniformly from $[0,1)$ and cover target $j$
if its interval contains one of the points $u,u+1,\ldots,u+r-1$.
Each of the $r$ points belongs to one interval, and each interval
contains at most one point because it is half-open and has length
at most one. This covers exactly $r$ distinct targets. The offsets
$u$ selecting target $j$ are the fractional parts of the points
in its interval. Split the interval at an integer if one lies in
its interior and translate the pieces into $[0,1)$. The translated
pieces have disjoint interiors because the original interval has
length at most one. Their total length, and hence the probability
of covering $j$, is $x_j$.

The defense can change only when a point $u+\ell$ crosses
an endpoint $s_j$. The $m+1$ endpoints include $s_0=0$ and $s_m=r$,
both with fractional part zero. Thus their fractional parts give
at most $m$ distinct cut points in $[0,1)$, including zero. With
the right endpoint $1$ adjoined, there are at most $m$ intervals
of positive length. Evaluate the defense at the midpoint of each
interval and give it probability equal to the interval's length,
adding probabilities if a defense repeats. The finitely many
cut points have probability zero in the uniform construction, so
this lottery has the same marginals. For rational $x$, the product
of the coordinate denominators is a common denominator for the
cumulative sums and interval lengths. Its bit length is at most
the sum of the denominator bit lengths, and doubling the product
gives a common denominator for the midpoints. Sorting the cut
points and computing the defenses and weights take polynomial
bit time in the encoding length of $x$.

\paragraph{Equilibrium conditions.}
Let $q_{ij}$ be the joint probability of type $i$ and an attack
on target $j$. Put $Q_j=\sum_i q_{ij}$ and $P_j=d_jQ_j$. At a
Bayes--Nash equilibrium, the defender maximizes its expected payoff
against the attack strategy and each retained attacker type minimizes
its expected cost against the defender's lottery. In terms of $x$ and
$q$, this is equivalent to the following conditions, with one common
threshold $\lambda\ge0$ in the last line.
\begin{align}
  &0\le x_j\le1,\qquad \sum_jx_j=r,\qquad
    q_{ij}\ge0,\qquad \sum_jq_{ij}=\pi_i, \label{eq:mass}\\
  &q_{ij}>0\ \Longrightarrow    F_{ij}(x_j)=\min_\ell F_{i\ell}(x_\ell), \label{eq:attack}\\
  &x_j<1\ \Longrightarrow\ P_j\le\lambda,\qquad
    x_j>0\ \Longrightarrow\ P_j\ge\lambda. \label{eq:defense}
\end{align}

A mixed defense and a conditional attack strategy yield $x,q$
satisfying~\eqref{eq:mass}. Conversely, these constraints allow
us to implement $x$ by the lottery above and recover the conditional
attack distributions $q_{ij}/\pi_i$. Given $x$, a type's strategy
is optimal exactly when it assigns positive probability only
to targets of minimum cost, giving~\eqref{eq:attack}.

The defender randomizes independently of the attacker's type and
action, so its expected payoff at coverage $x$ against $q$ is
$\sum_j c_jQ_j+\sum_j P_jx_j$. Thus the pressure $P_j$ is the
gain per unit of coverage at target $j$. If $x$ is optimal
and $j\ne\ell$ satisfy $x_j<1$ and $x_\ell>0$, transferring
$\varepsilon\in(0,\min\{1-x_j,x_\ell\}]$ from $\ell$ to $j$
gives a feasible deviation with gain $\varepsilon(P_j-P_\ell)$.
Consequently $P_j\le P_\ell$. This inequality holds also for
$j=\ell$. Since $0<r<m$, both index sets are nonempty.
All pressures are nonnegative, so any $\lambda$ between
$\max_{j:x_j<1}P_j$ and $\min_{\ell:x_\ell>0}P_\ell$
satisfies~\eqref{eq:defense}.

Conversely, if~\eqref{eq:defense} holds, then for any feasible
coverage $y$, the change in the defender's payoff is
\[
 \sum_j P_j(y_j-x_j)=\sum_j(P_j-\lambda)(y_j-x_j),
\]
since both coverages sum to $r$. If $x_j=0$, then $y_j-x_j\ge0$
and $P_j-\lambda\le0$. If $x_j=1$, then $y_j-x_j\le0$ and
$P_j-\lambda\ge0$. At an interior coordinate, $P_j=\lambda$.
Every summand is therefore nonpositive. The defender's lottery
is a best response because its expected payoff depends only on
its marginals. Together with~\eqref{eq:attack}, this proves the
equilibrium characterization.

\paragraph{Exact recovery from a pattern.}
A pattern specifies a set of marked pairs $(i,j)$, one reference
target $j_i$ per type with $(i,j_i)$ marked, and one of three
statuses for each target. A marked pair may carry positive attack
mass. The exact system imposes~\eqref{eq:mass}, $\lambda\ge0$,
and $q_{ij}=0$ for every unmarked pair. Its cost inequalities are
\begin{align*}
  F_{i j_i}(x_{j_i}) &\le F_{i\ell}(x_\ell)
                     &&\text{for every type }i\text{ and target }\ell,\\
  F_{ij}(x_j) &\le F_{i j_i}(x_{j_i})
                     &&\text{for every marked }(i,j).
\end{align*}
The first family makes each reference target a minimizer for its
type. The second makes every marked attack for that type attain
the same minimum. Each target's status specifies its coverage
and pressure constraints.
\[
 \begin{array}{c|cc}
 \text{Status} & \text{Coverage} & \text{Pressure}\\ \hline
 \text{lower}    & x_j=0 & P_j\le\lambda\\
 \text{upper}    & x_j=1 & P_j\ge\lambda\\
 \text{balanced} & 0\le x_j\le1 & P_j=\lambda
 \end{array}
\]
A balanced target may have either endpoint coverage, since
pressure equality implies both threshold inequalities. Every
feasible point of the exact system therefore satisfies
\eqref{eq:mass}--\eqref{eq:defense}. Conversely, an equilibrium
determines a feasible pattern by marking all minimizing attacks
for each type, choosing one reference per type, and using lower,
upper, and balanced status for coverage $0$, $1$, and strictly
between them, respectively. The system has $O(km)$ rows and
variables.

The relaxed system uses one residual variable $e\in[0,1]$.
Allow the left side of each cost inequality to exceed the right
side by at most $e$. The pressure rows become $P_j\le\lambda+e$
at lower targets, $P_j\ge\lambda-e$ at upper targets, and
$\lambda-e\le P_j\le\lambda+e$ at balanced targets. All
remaining constraints are imposed exactly.

\Needspace{7\baselineskip}
\begin{lemma}[Exact feasibility from a small residual]\label{lem:refit}
From the game data one can compute in polynomial bit time an
integer $H\ge1$ such that every pattern feasible at some residual
$e<1/H$ is feasible at $e=0$.
\end{lemma}

\begin{proof}
Keep all $n=km+m+2$ variables $(x,q,\lambda,e)$, including the
attack masses fixed to zero. Let $D$ be the product of the
denominators of the payoff coefficients and priors, and let $M$
be the least positive integer that bounds $r$ and the absolute
values of these rationals. Put all variables on the left of each
row and all constants on the right. A cost row has at most two
slope terms and the residual term on the left, and a difference
of two uncovered payoffs on the right. Its coefficients and
right-hand side have magnitude at most $2M$, even when the
slope terms involve the same variable. Every other row has
coefficients and right-hand side of magnitude at most $M$.
Multiplying every row by $D$ gives integers of magnitude at
most $C=2DM$, uniformly over the patterns. The explicit input
bounds $n$ and the bit lengths of $D$ and $M$ by polynomials in $L$.

The relaxed feasible set is bounded. The coverage and residual
variables lie in $[0,1]$, and $0\le q_{ij}\le\pi_i$. Since
$\sum_jx_j=r>0$, some target has positive coverage and hence
upper or balanced status. Its pressure row gives
$\lambda\le P_j+e\le\max_j d_j+1$, using
$Q_j\le\sum_i\pi_i=1$. Together with $\lambda\ge0$ this
bounds the remaining variable.

If the relaxed system is feasible, the minimum of $e$ is attained
on a nonempty face of this compact polytope. A vertex of that
face is also a vertex of the polytope. At any vertex, the equality
rows and tight inequality rows have normals that span the full
variable space. Otherwise, a nonzero vector orthogonal to
these normals would allow small displacements in both directions,
since the other inequalities have positive slack. This contradicts
extremality, including when the polytope has lower dimension.

Choose $n$ independent tight rows at a minimizing vertex and
let $A$ be their scaled coefficient matrix. By Cramer's rule,
a positive vertex value of $e$ is at least $1/|\det A|$,
since its numerator is a nonzero integer. Hadamard's inequality
gives $|\det A|\le(\sqrt n\,C)^n\le(nC)^n$. Take $H=(nC)^n$,
which has $O(n(\log n+\log C))$ bits and can be computed in
polynomial bit time. Feasibility at any $e<1/H$ now forces the
minimum residual to be zero. Each numerator determinant at the
minimizing vertex is also bounded in absolute value by $H$, since
the scaled right-hand sides are bounded by $C$. In particular,
when the exact system is feasible it has a rational solution of
polynomial encoding length.
\end{proof}

Use $\eta=1/(4H)$ as the error tolerance in the market construction.

\section{The quota sweep}\label{sec:sweep}

\paragraph{Bids and stable allocations.}
The market has one site for each $j\in S$ and one real buyer of
mass $\pi_i$ for each retained type $i$. A \emph{quote} is a
proposed coverage level $p_z=z/G$ for $z=0,\ldots,G$. Choose
\[
 G=\max\left\{1,\left\lceil \frac{\max_{i,\,j\in S}b_{ij}}{\eta}
                 \right\rceil\right\}.
\]
Then $b_{ij}/G\le\eta$, so rounding a coverage up to the next grid
point changes the attack cost by at most $\eta$.

The real bid $(i,j,z)$ lets buyer $i$ place mass at site $j$ at cost
$F_{ij}(p_z)$ per unit. Buyer $i$ can also leave mass outside the
market at cost
\[
 w_i=\min\bigl(\{F_{ij}(1):j\in S\}\ \cup\
                  \{F_{ij}(0):j\notin S\}\bigr).
\]
This is the least attack cost among the indicated endpoint
coverages. A real bid is eligible if its cost is at most $w_i$.
The full market includes every eligible real bid. Each buyer ranks
these bids by increasing cost, then by increasing site index, then
by increasing quote. Its outside option ranks after every eligible
bid, including those of cost $w_i$. Each site ranks real bids by
decreasing quote, breaking ties by increasing buyer index.

Let $d_{\max}=\max_j d_j$ and set
$\sigma=\eta/\max\{1,d_{\max}\}$. At each site and for every
$z=0,\ldots,G-1$, place a private buyer of mass $\sigma/G$ whose
sole bid ranks below all real bids at $p_{z+1}$ and above all real
bids at $p_z$. The private buyer prefers its bid to its outside
option. Each site thus has $\sigma$ units of private mass
available. The grid size $G$ and the mass $\sigma$ have polynomial
bit length and can be computed in polynomial bit time.

At pressure $t\ge0$, site $j$ has quota $t/d_j$. An allocation
specifies a nonnegative mass on each ordinary bid (real or
private), each buyer's outside option, and each site's vacancy.
A buyer's ordinary holdings and outside balance sum to its mass.
A site's ordinary holdings and vacancy sum to its quota.
The quota bounds the total mass at a site, and the buyer's
mass bounds its total purchases. Each ordinary bid can carry
any mass consistent with these balances. At a site with no
vacancy, the real mass is $t/d_j$ minus the private purchases.
Multiplying by $d_j$ puts its contribution to the defender's
pressure between $t-d_j\sigma$ and $t$. Our choice of $\sigma$
ensures $d_j\sigma\le\eta$.

An endpoint's \emph{records} are its incident bids together with
its outside option if it is a buyer, or its vacancy if it is a
site. All rankings are strict, with the outside option or vacancy
last at its endpoint. An endpoint \emph{accepts} an ordinary bid
if it holds positive mass on a strictly worse record. A bid in
the market \emph{blocks} when both endpoints accept it. Both can
then replace some of their worse holdings by mass on that bid.
An allocation is \emph{stable} if no bid in the market blocks.
This is a form of ordinal transportation~\cite{baiou-balinski}.

\paragraph{Grouping private buyers.}
A restriction keeps all private bids and outside options, all
eligible real bids at quote $1$, and a chosen subset of the other
eligible bids. The quote-$1$ bids are \emph{permanent} and the other
eligible bids are \emph{optional}. In a stable allocation the
private buyers at a site fill in descending order of site rank.
Indeed, an unfilled private buyer would block against a positive
holding on any lower-ranked private bid at its site.

In a restriction, sort the distinct retained quote indices at each
site after adjoining $0$ and $G$. For consecutive indices $a<b$,
replace the private buyers in the $b-a$ intervening grid gaps by
one private buyer of mass $(b-a)\sigma/G$. Its bid takes the
position of the group in the site's order. Each retained real bid
has the same rank comparison with all members of the group.
To expand the grouped allocation, distribute each group's purchase
to its members in descending rank and assign the remaining mass
of each member to its outside option. This preserves the site
quotas and buyer balances.

A stable grouped allocation expands to a stable allocation of the
restriction. A retained real bid sees the same comparisons with
private holdings before and after expansion. Within each group,
descending fill rules out a block against another member's bid.
If a private bid blocks against a worse holding outside its group,
the group has positive outside balance and its bid blocks against
the corresponding holding in the grouped allocation. This includes
the case in which the worse holding is vacancy. A site with $s$
distinct retained indices strictly between $0$ and $G$ has $s+1$
groups. Thus the total number of groups is at most the number of
retained real bids plus the number of sites, and the algorithm
stores only the grouped market.

\paragraph{Coverage and acceptance at a site.}
For $j\in S$, let $U_j$ be the site's total private purchases.
The coverage is the fraction of its private mass left unbought,
\begin{equation}\label{eq:coverage}
 x_j=1-\frac{U_j}{\sigma}.
\end{equation}
Set $x_j=0$ for $j\notin S$. Then every $x_j$ lies in $[0,1]$,
and the defender's budget is met exactly when
$\sum_{j\in S} U_j=\sigma(m_+-r)$.

In any stable allocation of a restriction, vacancy at site $j$
forces $U_j=\sigma$ and hence $x_j=0$, since an unfilled private buyer
would block against the vacancy. A positive real holding at
quote $p$ forces every private bid above $p$ to be filled by the
same argument. Those bids have total mass $\sigma(1-p)$, so any
positive real holding satisfies $p\ge x_j$.

Now consider any eligible real bid at site $j$ with quote $p$,
whether retained or omitted. Descending fill implies that the
site has a positive private holding below $p$ exactly when
$U_j>\sigma(1-p)$, or equivalently $p>x_j$. If $p<x_j$, there
is no vacancy because $x_j>0$, and every positive real holding
has quote at least $x_j$. At $p=x_j$, the only possible worse
holdings are vacancy and lower-ranked bids at the same quote.
Thus the site accepts precisely in the following cases.
\[
 \begin{array}{c|l}
 \text{Quote} & \text{When the site accepts the bid}\\ \hline
 p>x_j & \text{Always}\\
 p=x_j & \text{Positive vacancy or a positive lower-ranked real holding at }p\\
 p<x_j & \text{Never}
 \end{array}
\]
The rule uses only $U_j$, the real holdings, and the vacancy.
It can be applied directly to a grouped allocation even if the
omitted quote falls inside a private group.

\paragraph{Sweeping the quotas.}
Set the upper sweep pressure to $\overline t=1+d_{\max}$.

\Needspace{7\baselineskip}
\begin{lemma}[Sweeping to the coverage budget]\label{lem:sweep}
For any restriction, a deterministic sweep produces stable
allocations for all $t\in[0,\overline t]$. The private totals
$U_j(t)$ are continuous and nondecreasing, so the first pressure
at which total coverage equals $r$ is well defined and positive.
Given the grouped market, the sweep computes that pressure and
a stable allocation there in polynomial bit time in its binary
description.
\end{lemma}

\begin{proof}
At $t=0$ every buyer holds its entire mass outside and every site
has quota zero. This allocation is stable. Work in the grouped
market, using descending fill whenever interpreting its
allocations in the restriction.

\emph{The transfer graph.}
The vertices are the buyers, the sites, and a terminal with no
outgoing arc. A buyer's \emph{worst holding} is its lowest-ranked
record of positive mass. It exists because every buyer has positive
mass. A buyer accepts a bid exactly when the bid is strictly
better than this holding. Each site points to the buyer of its
highest-ranked bid accepted by its buyer. Label this arc by
an increase on that bid, called the site's \emph{proposal}.
If there is no such bid, point to the terminal with an increase
in vacancy. Each buyer points to the site of its worst holding,
or to the terminal if the worst holding is outside. Label the
arc by a decrease on that holding. For example,
\[
 \underbrace{j}_{\text{site}}
 \xrightarrow{\text{increase proposed bid}}
 \underbrace{i}_{\text{buyer}}
 \xrightarrow{\text{decrease worst held bid}}
 \underbrace{\ell}_{\text{site}}.
\]
Increasing the proposed bid at $j$ and reducing the worst holding
by the same amount preserves buyer $i$'s balance and frees room at
site $\ell$. Arc labels distinguish bids with the same endpoints.
The same bid cannot be labeled for both increase and decrease,
since an accepted bid is strictly better than the buyer's worst
holding. Fix an order on the vertices and bid lists for all
choices in the sweep.

\emph{Cycle update.}
If the graph has a directed cycle, choose a simple one in the
fixed order and hold $t$ fixed. Increase the proposals and
decrease the worst holdings on the cycle by the same amount.
Each cycle vertex has one incoming and one outgoing arc on the
cycle, so all balances are preserved. Take the smallest mass
on a decreasing record of the cycle as the update amount. This
is positive, and at least one record empties. Recompute the
graph from the resulting allocation.

\emph{Quota increase.}
If the graph is acyclic, inject rate $1/d_j$ at each site $j$.
In topological order pass the incoming rates and any injection
at a vertex along its outgoing arc. Use the resulting rates as
the changes in the labeled records per unit increase in $t$.
Each buyer's holdings increase and decrease at the same rate.
At each site the increase on its outgoing record minus the
decreases on its incoming records is exactly $1/d_j$. Thus the
balances hold throughout the affine step. Advance to the first
exhaustion of a record with positive decrease rate, to the
first budget contact, or to $\overline t$, whichever comes first.
An exhaustion time is the current mass divided by its decrease
rate. Update all masses at the chosen increment, so all records
that exhaust together are zero when the graph is recomputed.

\emph{Stability and number of updates.}
In both kinds of update, any buyer receiving mass takes it on
bids better than its worst holding at the start of that update.
The worst rank stays fixed until that holding empties, when the
rank strictly improves. Thus refusal is permanent and the
highest-ranked acceptable bid at a site can only move down its
list.

Inductively, if a site has a proposal then every positive
ordinary holding at that site ranks at least as high as the
proposal. A site with positive vacancy has no proposal.
These statements hold at zero quotas. During an update only
proposals get new ordinary mass, and vacancy increases only at
a site with no proposal. When the graph is recomputed, the
proposal can only move down the list or disappear. A site with
no proposal can never acquire one. The two statements therefore
hold after recomputation, including at simultaneous exhaustions.
They also give stability throughout the update. A bid preferred
by a site to a positive ordinary holding must rank above its
proposal, if any, at the start of the update. Its buyer refused
it at the start and still refuses it. If the site holds vacancy,
all its bids were already refused. In particular, at any
allocation of the sweep with its graph recomputed, a positive
ordinary bid other than its site's proposal is refused by the
buyer. Since the buyer holds positive mass on it, it must be
that buyer's worst holding.

When a buyer's worst holding empties, future increases are only
on bids better than its new worst holding. The exhausted record
therefore stays empty. Each update thus exhausts a distinct
buyer record, except for a step stopping at the budget or upper
pressure. There are at most linearly many updates in the number
of records. Each step has positive length in its update
parameter, since decreasing records are positive at the start.

\emph{First budget contact.}
A private buyer accepts its only bid as long as it has outside
mass. Its outgoing arc then leads to the terminal, so a cycle
leaves all private holdings fixed. On each affine interval
private purchases can only grow. Hence the $U_j$ are continuous
and nondecreasing in $t$, even at pressures with cycle updates.
If several allocations occur at one pressure, they share the
same private totals. At a first budget contact use the allocation
at the end of the incoming affine step, before any cycle updates
at that pressure.

To see that contact occurs, consider the sweep ignoring the
budget stop. The bound on updates ensures that it reaches
$\overline t$. At that pressure, $\overline t\ge1+d_j>
d_j(1+\sigma)$ because $d_j\sigma\le\eta<1$. Each quota therefore
exceeds $1+\sigma$, whereas the total real mass in the market is
one and the available private mass at the site is $\sigma$.
Every site has vacancy, so each has $U_j=\sigma$. Total coverage
starts at $m_+$, is continuous and nonincreasing, and ends at zero.
Since $0<r<m_+$, it equals $r$ for the first time at a positive
pressure. Before contact the private total is strictly below
$\sigma(m_+-r)$. On an affine step it can reach this value
only if its rate is positive, and the candidate increment is
the remaining private mass needed divided by this rate. This
test includes a contact coinciding with any exhaustion.

\emph{Bit complexity.}
Let $B_0$ be a common denominator for all buyer masses,
$\overline t$, and $\sigma(m_+-r)$. Let $D$ be a common
denominator for the injection rates $1/d_j$. Products of the
corresponding denominators give such integers of polynomial
bit length. On an acyclic step each injection follows a single
path to the terminal. Each record rate, in absolute value,
is therefore a sum of a subset of the injection rates. Its
denominator divides $D$, and its numerator on the scale $D$
has polynomial bit length.

Suppose all current masses and $t$ have denominators dividing
a common multiple $B$ of $B_0$. An exhaustion of mass $a/B$
at rate $c/D>0$ gives increment $aD/(Bc)$. Multiplying this
increment by any record rate gives a change with denominator
dividing $Bc$, which also serves for the new pressure.
The budget increment has the same form, with $a/B$ equal to the
gap to the target private total and $c/D$ the total private rate.
The latter sums at most as many rates as there are records, so
$c$ still has polynomial bit length. A stop at $\overline t$
uses a pressure increment with denominator dividing $B$ and
gives updated masses on scale $BD$. A cycle adds and subtracts
masses on the current scale $B$.

There are only linearly many updates, each enlarging the common
denominator by a factor of polynomial bit length. Numerators
also have polynomial bit length, since $t\le\overline t$ and
the masses are bounded by buyer masses and site quotas at
$\overline t$. The graph and rates can be recomputed by scanning
the explicit lists and traversing the graph at each step.
Exact comparisons and rational updates thus take polynomial
bit time.
\end{proof}

\section{The quote search}\label{sec:search}

\paragraph{Testing a trial.}
A trial selects a set $R$ of optional bids and runs the quota sweep
on the restriction with optional set $R$. Let $\widehat x$ be its
first-contact coverage. For each type $i$, let $j_i$ be the
least-index minimizer of $F_{ij}(\widehat x_j)$ over all targets.
Use $j_i$ as the reference target and mark the pairs
\[
 E_\eta(\widehat x)=\bigl\{(i,j):F_{ij}(\widehat x_j)\le
                         F_{i j_i}(\widehat x_{j_i})+\eta\bigr\}.
\]
Give target $j$ lower status if $\widehat x_j=0$, upper status if
$\widehat x_j=1$, and balanced status otherwise. These choices give a
pattern as in Section~\ref{sec:recovery}. The trial coverage selects
the pattern. The LP may find a different coverage $x$ satisfying it.
A deterministic rational LP algorithm~\cite{schrijver} either
finds a feasible point $(x,q,\lambda)$ of the exact system or
certifies infeasibility. A feasible point gives an exact equilibrium
in the compact representation. An infeasible system is a failed trial.

\Needspace{6\baselineskip}
\paragraph{Selecting quotes by weight.}
For each pair $(i,j)$ with $j\in S$, the eligible optional indices
are the $z$ with $0\le z<G$ and $F_{ij}(p_z)\le w_i$. They form
a prefix of $0,\ldots,G-1$ because the cost is nondecreasing in $z$.
Find the length of this prefix by binary search and give each of
its indices weight one. Set $h=k+m_+$ and $J=4h$. For a nonempty
prefix of total weight $V$, the $a/J$ quantile is the first index
at which cumulative weight, including that index, reaches $aV/J$.

\begin{center}
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\linewidth}
\textbf{Quote search}\par\smallskip
\textit{Input.} The game data, the grid, and the initial weights.\par
\textit{Output.} An exact solution $(x,q,\lambda)$ of the compact
equilibrium conditions.\par
\begin{enumerate}
  \setlength{\topsep}{4pt}
  \setlength{\itemsep}{2pt}
  \setlength{\parsep}{0pt}
  \item For each pair with eligible optional indices, retain the
  bids at the quantiles $a/J$ for $a=1,\ldots,J-1$. Retain a bid
  once if several quantiles select it. Include the permanent bids,
  outside options, and grouped private buyers.
  \item Run the quota sweep to first contact and read the
  trial coverage $\widehat x$.
  \item Form the pattern from $\widehat x$ and solve its exact
  linear system. Return $(x,q,\lambda)$ if feasible.
  \item On failure, double the weights of the optional bids
  that block at the contact allocation and return to Step~1.
\end{enumerate}
\end{minipage}}
\end{center}

\Needspace{6\baselineskip}
\paragraph{Example.}
Take one attacker type, two targets, one defender resource, and
$d_1=d_2=1$. Suppress the type index and write
$F_1(x_1)=x_1$ and $F_2(x_2)=x_2+1/5$. To illustrate the LP test
and the weight update, start with the restriction containing only
permanent real bids. The outside cost is $1$, so the sole
permanent bid is the cap bid at target~1. As the common quota $t$
rises from zero to $\sigma$, target~1 buys real mass and target~2
buys private mass. The budget requires $U_1+U_2=\sigma$.
It is first met at $t=\sigma$, with $U_1=0$, $U_2=\sigma$, and
$\widehat x=(1,0)$.

The attack costs at $\widehat x$ are $1$ and $1/5$. Since
$\eta\le1/4<4/5$, only target~2 is marked. The exact pattern assigns
all attack mass to target~2 and fixes the coverage at $(1,0)$.
The defender pressures are $P_1=0$ and $P_2=1$, so upper status
at target~1 requires $\lambda\le0$, while lower status at
target~2 requires $\lambda\ge1$. The exact system is infeasible.

At this contact the buyer holds $1-\sigma>0$ outside, so it accepts
every eligible real bid, including all bids on target~2 with
$p_z\le4/5$. Site~2 accepts every positive quote because its
coverage is zero. It rejects quote zero because it has no vacancy
and all its positive holdings are private bids ranked above zero.
Site~1 rejects all optional quotes because its coverage is one.
The weight update therefore doubles exactly the indices
$1\le z\le\lfloor 4G/5\rfloor$ on target~2.

An exact equilibrium of the game covers target~1 with probability
$3/5$ and target~2 with probability $2/5$, with the attacker
choosing each target with probability $1/2$. The two attack costs
are both $3/5$ and the two defender pressures are both $1/2$.

The full market can contain exponentially many quotes. We use
its sweep to prove that the search terminates.

\begin{lemma}[The full market passes the LP test]\label{lem:fulltest}
The pattern from the full market's first budget contact has a
feasible exact system.
\end{lemma}

\begin{proof}
Let $\widehat x$ and $t$ be the full market's contact coverage
and pressure. For each type $i$, put
$\phi_i=\min_\ell F_{i\ell}(\widehat x_\ell)$, with the minimum
over all targets. We first bound the cost of every positive
holding of buyer $i$, including any outside balance, by
$\phi_i+\eta$.

Every eligible bid costs at most $w_i$, and the outside option
costs $w_i$. Fix a target $\ell\in S$ with
$\widehat x_\ell<1$, and take the first grid quote $p$ strictly
above $\widehat x_\ell$. If the bid at $p$ is eligible for
buyer $i$, it is present in the full market and site $\ell$
accepts it by the rule in Section~\ref{sec:sweep}. A holding
of strictly greater cost would make buyer $i$ accept it too,
contradicting stability. If the bid is ineligible, its cost
exceeds $w_i$. In either case, every positive holding costs
at most $F_{i\ell}(p)\le F_{i\ell}(\widehat x_\ell)+\eta$,
because $p-\widehat x_\ell\le 1/G$. For $\ell\in S$ with
$\widehat x_\ell=1$, and for $\ell\notin S$ with
$\widehat x_\ell=0$, the definition of $w_i$ gives
$w_i\le F_{i\ell}(\widehat x_\ell)$. Taking the minimum over
$\ell$ proves the bound.

Construct joint attack masses $q_{ij}$ as follows. Assign every
real purchase of buyer $i$ at site $j$ to attack $j$. A quote
carrying positive mass satisfies $p\ge\widehat x_j$, so the
actual attack cost $F_{ij}(\widehat x_j)$ is at most its
quoted cost. Assign any outside balance to a target attaining
$w_i$ in its defining formula. If this target is in $S$ and
has coverage less than one, its cap bid would block, since the
site accepts quote $1$ and the buyer prefers that eligible bid
to outside. Thus any such target in $S$ is fully covered.
Targets outside $S$ have zero coverage. In both cases the
actual cost is $w_i$. Consequently every assigned mass is
nonnegative, the type totals are $\pi_i$, and positive masses
lie on marked pairs.

Put $P_j=d_j\sum_i q_{ij}$. A site $j\in S$ with
$\widehat x_j>0$ has no vacancy, so its real purchases total
$t/d_j-U_j$. The reassignment of outside balances can only
increase the attack mass at $j$. Hence
$P_j\ge t-d_j U_j\ge t-\eta$. A site with
$\widehat x_j<1$ receives no outside mass, so $P_j\le t$
by its quota. For $j\notin S$, both $\widehat x_j$ and $P_j$
are zero. Thus
\[
 \widehat x_j<1\ \Longrightarrow\ P_j\le t,\qquad
 \widehat x_j>0\ \Longrightarrow\ P_j\ge t-\eta .
\]

We now have a feasible point of the relaxed pattern at
$(x,q,\lambda,e)=(\widehat x,q,t,\eta)$. The budget holds at
contact and the attack masses meet all the exact mass and
support constraints. The reference targets minimize cost at
$\widehat x$, and every marked pair is within $\eta$ of its
reference by definition, including marked pairs with zero
attack mass. The pressure bounds give the relaxed rows for
all three statuses. Since $\eta<1/H$, Lemma~\ref{lem:refit}
gives feasibility at $e=0$.
\end{proof}

\begin{lemma}[Invariance of private purchases]\label{lem:invariance}
In a fixed restriction at a fixed pressure, all stable allocations
have the same purchase from each private buyer in the expanded
market.
\end{lemma}

\begin{proof}
Compare two stable allocations $X,Y$ on the expanded market. For
each record $e$, write $\Delta_e=X_e-Y_e$. At each buyer and
each site the incident differences sum to zero, since its total
mass is fixed. The sum of the absolute differences of either sign
at that vertex is therefore half the total absolute difference
there.

For this proof apply the acceptance test to all records. A record
is accepted at an endpoint if that endpoint holds positive mass
on a strictly worse record. For each $e$ with $\Delta_e\ne0$,
count a rejection at each incident endpoint that refuses $e$ in
the allocation with less mass on $e$. Stability gives at least
one counted rejection on every differing ordinary bid. An
outside option or vacancy is always refused at its sole endpoint,
because it ranks last there.

At a fixed endpoint, suppose a record $e$ with $\Delta_e>0$
is counted as rejected in $Y$. Any record $f$ there with
$\Delta_f<0$ has positive mass in $Y$, so $f$ must rank above
$e$. In $X$ the endpoint holds positive mass on $e$ and therefore
accepts $f$. Hence a vertex can have counted rejections of only
one sign. Weight each counted rejection on $e$ by $|\Delta_e|$.
The weight at a vertex is at most half its total incident
absolute difference.

Let $A$ be the sum of the absolute differences on ordinary bids,
$B$ the sum on outside options and vacancies, and $Z$ the total
weight of counted rejections. Each differing record contributes
at least once to $Z$. In the vertex upper bounds each ordinary
bid has two endpoints and each other record has one, so
\[
 A+B\le Z\le A+\frac{B}{2}.
\]
Thus $B=0$ and all outside balances and vacancies agree. The
purchase from a private buyer is its mass minus its outside
balance, so that purchase agrees in $X$ and $Y$.
\end{proof}

\Needspace{9\baselineskip}
Let $\mathcal H$ be the set of all optional bids and let $t_R$
denote the first contact pressure of the restriction with optional
set $R$. In the full market, let $W\subseteq\mathcal H$ be the
optional bids carrying positive mass at $t_{\mathcal H}$.
To count them, consider the grouped transfer graph at the contact
allocation. By the invariant in the proof of
Lemma~\ref{lem:sweep}, each positive real bid is either its
site's proposal or its buyer's worst holding. There is at most
one proposal per site and one worst holding per buyer. Thus
\begin{equation}\label{eq:witnesssize}
 |W|\le k+m_+=h .
\end{equation}
This set is fixed throughout the analysis.

\Needspace{8\baselineskip}
\begin{lemma}[A fixed witness for failed trials]\label{lem:contact}
Let $R$ be any optional set. If no bid in $W$ blocks at its
contact allocation, the contact coverages of $R$ and $\mathcal H$
are equal. In particular, a failed trial with optional set $R$
has a blocker from $W\setminus R$.
\end{lemma}

\begin{proof}
Use expanded private lists so that the private records agree
across restrictions. Both contact allocations are feasible
in the restriction with optional set $R\cup W$ at their
respective pressures. Extend the $R$ allocation by assigning
zero mass to the added bids. The full allocation can discard
the bids outside $R\cup W$, which all have zero mass at contact.
Stability in the union follows as shown below.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.25\linewidth}p{0.14\linewidth}p{0.52\linewidth}@{}}
\hline
\textbf{Allocation} & \textbf{Pressure} & \textbf{Why it is stable on $R\cup W$}\\
\hline
Restricted contact & $t_R$ & The added bids in $W$ do not block.\\
Full-market contact & $t_{\mathcal H}$ &
Each retained bid has the same acceptance comparisons after deleting bids of zero mass.\\
\hline
\end{tabular}
\end{center}

Consider the union sweep over $[0,\overline t]$. By
Lemma~\ref{lem:invariance} and~\eqref{eq:coverage}, each contact
allocation has the same coverage as the union sweep at its
pressure. Along that sweep the earlier vector is at least the
later vector in each coordinate. Their sums both equal $r$, so
the vectors agree. Because the pattern is a deterministic
function of coverage, Lemma~\ref{lem:fulltest} implies that the
trial passes the LP test. Thus on failure some bid in $W$
blocks, and stability on $R$ ensures that this bid is omitted.
\end{proof}

\paragraph{Finding the blocker interval.}
Fix a pair $(i,j)$. The buyer accepts an initial segment of
the eligible optional indices. Indeed, within the pair it
prefers smaller $z$, by cost or by the tie rule. Compare bids
with the buyer's worst holding and use binary search to find
the length $u_{ij}$ of this segment. The eligible optional bids
accepted by the buyer have indices $0\le z<u_{ij}$.

For site acceptance, start at $\ell_{ij}=\lceil G\widehat x_j\rceil$.
If $G\widehat x_j$ is an integer and the site refuses the bid
at that quote, increase $\ell_{ij}$ by one. The rule in
Section~\ref{sec:sweep} gives exactly the blocker indices
$\ell_{ij}\le z<u_{ij}$. The interval is empty if
$\ell_{ij}\ge u_{ij}$. In particular, no index is used if the
start is at or above $G$.

Scan the contact allocation to record each buyer's worst holding
and each site's vacancy. At a site with $G\widehat x_j$ integral,
also record the largest buyer index with a positive real holding
at that quote, if any. At equality the site accepts if it has
vacancy or if the recorded buyer index is greater than $i$.
The binary search and the site test use $O(\log(G+1))$ exact
comparisons per pair.

\paragraph{Number of failures.}
A blocker interval contains no selected quantile, by stability
on the trial restriction. For a nonempty blocker interval let
$V$ be the total weight of its pair, and let $a$ and $b$ be the
cumulative weights immediately before the interval and through
its end. If $b-a>V/J$, then $a<b-V/J\le V-V/J$. The integer
$s=\lfloor Ja/V\rfloor+1$ lies in $\{1,\ldots,J-1\}$ and
satisfies $a<sV/J\le a+V/J<b$. The index at which cumulative
weight first reaches $sV/J$ would lie in the interval, a
contradiction. Thus doubling the blocker interval adds at most
$V/J$ to the pair's total. The same bound holds for an empty
interval, whose weight is zero.

\Needspace{7\baselineskip}
If $W$ is empty the first trial succeeds by Lemma~\ref{lem:contact}.
Otherwise, in any prefix of $T$ failures, each failure doubles
at least one weight in $W$. By~\eqref{eq:witnesssize}, some bid
in $W$ has been doubled at least $T/h$ times. Its initial
weight is one. Its pair starts with total weight at most $G$
and grows by a factor of at most $1+1/J$ per failure. The
bid's weight is bounded by its pair's total, so
\[
 2^{T/h}\le G(1+1/J)^T.
\]
Taking logarithms and using $\log(1+1/J)\le1/J=1/(4h)$ gives
$T(\log 2-1/4)/h\le\log G$. This bounds every prefix of
failures, so the algorithm succeeds after
$O(h\log(G+1))$ trials, including its successful trial. In
particular, when $G=1$ there are zero failures.

\paragraph{Implementation and output.}
A trial retains at most $J-1$ optional bids and at most one
permanent bid per pair. After grouping private buyers, there
are $O(km_+J)$ explicit records by Section~\ref{sec:sweep}.
Only the retained bids and groups are constructed.

Store each nonempty eligible prefix as a list of integer
intervals with a constant weight on each. Initially there is
one such interval per nonempty pair. To double a blocker
interval, split at its endpoints as needed and double the
weights of the pieces it contains. After $T$ failures there
are at most $1+2T$ intervals per nonempty pair, with lengths
at most $G$ and weights at most $2^T$. Each cumulative weight
is at most $G2^T$. To find the $a/J$ quantile, scan the list for
the first interval whose ending cumulative weight is at least
$aV/J$. If it has weight $w$ per index and total weight $U$
precedes it, take its $\lceil(aV-JU)/(Jw)\rceil$-th index,
counting from one. These operations use integer arithmetic on
numbers of polynomial bit length.

The grouped masses, bid costs, and quota rates have polynomial
bit length in $L$. Lemma~\ref{lem:sweep} bounds the bit cost
of the sweep and the size of its contact allocation. Computing
the pattern and testing blockers use exact comparisons on
these rational data. The exact system has $O(km)$ rows and
variables with coefficients of polynomial bit length, so the
rational LP test uses polynomial bit time and returns a
polynomial-bit feasible point on success. Since $k$, $m$,
and $\log(G+1)$ are polynomially bounded in $L$, the trial
bound gives total deterministic bit time $L^{O(1)}$.

For each retained type return the conditional distribution
$q_{ij}/\pi_i$. For each omitted type choose the least-index
cost minimizer at the returned coverage $x$. Construct the
defender's rational lottery from $x$ by the method in
Section~\ref{sec:recovery}. These final operations take
polynomial bit time and complete the proof of
Theorem~\ref{thm:main}.

\Needspace{9\baselineskip}

\end{document}